\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathcal F}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\author{Andres Aguilera\\[2pt]{\small Independent Researcher \quad $\cdot$ \quad \href{https://orcid.org/0009-0006-3160-0684}{ORCID 0009-0006-3160-0684}}}
\date{}
\hypersetup{pdfauthor={Andres Aguilera}}
\title{Frankl's conjecture for random $k$-set generators,\\ linear hypergraphs, and Steiner designs}
\hypersetup{pdftitle={Frankl's conjecture for random k-set generators, linear hypergraphs, and Steiner designs}}
\newcommand{\G}{\mathcal G}
\newcommand{\M}{\mathcal M}
\newcommand{\PP}{\mathbb P}

\begin{document}
\maketitle
\begin{abstract}
Choose any positive number of independent uniform k-subsets of an n-element set and form all their distinct unions. As n tends to infinity, the probability that some element occurs in at least half the unions tends to one, uniformly in k and the number of generators. We prove a fractional packing criterion for arbitrary union-closed families, a local bound for a shortest generator, and a spectral criterion for regular linear hypergraphs. The latter applies to Steiner 2-designs in an explicit asymptotic range. The general union-closed sets conjecture remains open.
\end{abstract}

\section{Results and conventions}
An element is abundant if it occurs in at least half the members of the family. For a finite list $\G$ of nonempty subsets of $[n]$, let $\F$ be the set of its distinct unions, including the empty union. Repetitions in the list do not give extra weight to unions. A list is linear if distinct entries meet in at most one element.

\begin{theorem}\label{random}
For $1\le k\le n$ and $g\ge1$ sample $g$ independent uniform $k$-subsets of $[n]$. Then
\[
 \sup_{1\le k\le n,\ g\ge1}\PP(\F\text{ has no abundant element})\longrightarrow0
 \qquad(n\to\infty).
\]
\end{theorem}

The probability here concerns a random presentation. Sampling a union uniformly from the resulting family is in general different from taking the union of a random sublist. Our proof exploits both distributions. We first give deterministic criteria at high and low degrees and under expansion. For example, a linear collection of $k$-sets in a union-closed family suffices when its average degree on its own support is at least $(2^{k-1}-1)/(k-1)$, regardless of the other members. For Steiner $2$-designs with index one, mean size at least $n/2$ follows when $n\le(1-\delta)k^2\ln k$ for fixed $0<\delta<1$ and sufficiently large $k$.

Knill~\cite{K} studied point degree two. Ganz~\cite{G} treats linear systems of degree at most four, other bounded ranges, and estimates for large generators. The unrestricted degree-three case is treated in~\cite{A}. Here the number of random generators has no degree restriction. We use a closure criterion from~\cite{L} in one regime of the proof. Frankl's conjecture for all deterministic lists remains open. All entropies and logarithms are in nats except where the base is displayed.

\section{A criterion using minimal differences}

In this section let $\F$ be any union-closed family on its nonempty support $I$, with $\varnothing$ adjoined if necessary. Removing it later only raises positive frequencies. Let $\M_i$ denote the inclusion-minimal members containing $i$. Give each incidence $i\in e\in\F$ a weight $\beta_{i,e}\ge0$. Put $w_i=\sum_{e\ni i}\beta_{i,e}$ and $w(T)=\sum_{j\in T}w_j$.

\begin{lemma}\label{res}
Suppose $w(I)>0$ and for every $i$, every $f\in\M_i$ and $i\in T\subseteq f$,
\begin{equation}\label{test}
 \sum_{e\ni i}\beta_{i,e}\,2^{|e\cap T|-1}\le w(T).
\end{equation}
Then $\sum_{X\in\F}(2w(X)-w(I))\ge0$. In particular some element of positive weight is abundant.
\end{lemma}
\begin{proof}
Pair members differing in just one coordinate for each coordinate separately. Each failed addition $Y+i\notin\F$ from $Y\in\F$, $i\notin Y$, contributes a deficit $w_i$. Each failed deletion $X-j\notin\F$ from $X\in\F$, $j\in X$, supplies $w_j$.

For each portion $\beta_{i,e}$ of a deficit choose $f\in\M_i$ so that $A=f\setminus Y$ is inclusion-minimal among such differences contained in $e\setminus Y$. This is possible by taking a minimal member inside $e$. Send the portion to $X=Y\cup f$. We have $A=X\setminus Y$, $i\in A$ and $|A|\ge2$. On $X$ define $p\to q$ when every member contained in $X$ and containing $p$ also contains $q$. This relation is reflexive and transitive.

Every $j\in A$ is implied by $i$. Indeed any member witnessing the contrary would have a smaller difference with $Y$ even after taking a minimal submember through $i$. Conversely any $p$ implying some $j\in A$ belongs to $A$, since $Y$ witnesses the opposite for $p\in Y$.

Contract mutual implications and call a class with no distinct predecessor a source. The class $B$ of $i$ is a source since all its predecessors are in $A$ and implied by $i$. Let $T_B$ consist of the points implied by this source and no other source. Then $B\subseteq A\subseteq T_B$ by the two properties above, and the sets $T_B$ are disjoint. For each $i\in B$, $T_B$ lies inside any minimal member through $i$ contained in $X$.

Set $T=T_B=B\sqcup L$, $b=|B|$. Every $j\in L$ gives a failed deletion in $X$, as does each $j\in B$ if $b\ge2$. For fixed $X,i,A$ the origin is determined and $e$ must contain $A$. Counting possible subsets $A\setminus B$ of $e\cap L$ bounds the total sent from this source by
\[
 \sum_{i\in B}\sum_{e\supseteq B}\beta_{i,e}2^{|e\cap L|}
      -\one_{\{b=1\}}w(B)
 \le b2^{1-b}w(T)-\one_{\{b=1\}}w(B).
\]
For $b=1$ the empty difference outside $B$ is excluded. The inequality uses~\eqref{test}, since $2^{|e\cap L|}=2^{1-b}2^{|e\cap T|-1}$ when $e\supseteq B$. As $b\le2^{b-1}$, the available failed deletions suffice.
\end{proof}

For a generating list with sizes at most $k\ge2$ write $d_i$ for the degree and $c_{ij}$ for the codegree, counting repetitions. A sufficient condition is
$c_{ij}\le d_j(k-1)/(2^{k-1}-1)$ for all distinct $i,j$. Indeed take unit weights on generator incidences, adding repetitions. Every member minimal through a point is a generator. Apply $2^t-1\le t(2^{k-1}-1)/(k-1)$ to $t=|(T-i)\cap e|$ and sum.

\section{A fractional packing of members}

\begin{theorem}\label{pack}
Let $E$ be a nonempty collection of members of sizes at least two with union $U$. Suppose $c_e\ge0$ and $\sum_{e\supseteq\{i,j\}}c_e\le1$ for each distinct pair, with sums over $E$. If
\[
       \sum_{e\in E}c_e D(|e|)\ge |U|,\qquad
       D(k)=\frac{k(k-1)}{2^{k-1}-1},
\]
then some element of $U$ is abundant in $\F$.
\end{theorem}
\begin{proof}
For $w\ge0$ on $U$ set
\[
 f_{e,i}(w)=\min_{\varnothing\ne T\subseteq e-i}
                 \frac{w(T)}{2^{|T|}-1},\qquad
 G_i(w)=\sum_{e\in E:\,i\in e} c_e f_{e,i}(w).
\]
If $0\ne w\le G(w)$, distribute each $w_i$ among incidences with $\beta_{i,e}\le c_e f_{e,i}(w)$. Extend by zero off $U$. For any $S$ missing $i$,
\[
 \sum_{e\ni i}\beta_{i,e}(2^{|e\cap S|}-1)
 \le\sum_{e\ni i}c_e w(e\cap S)\le w(S),
\]
which implies~\eqref{test}. Otherwise iterate $w^{(0)}=0$,
$w^{(j+1)}=\mathbf1+G(w^{(j)})$. The iterates increase. An unbounded subsequence normalized by its norm would give a nonzero $w\le G(w)$ by compactness, continuity and homogeneity. Thus the limit satisfies $w>G(w)$ and is positive. Summing $G_i(w)/w_i<1$ contradicts the hypothesis by the next lemma.
\end{proof}

\begin{lemma}\label{scalar}
For $k=|e|\ge2$ and all positive weights,
$\sum_{i\in e}f_{e,i}(w)/w_i\ge D(k)$.
\end{lemma}
\begin{proof}
Write $k=N+1$, $C_t=2^t-1$ and $w_1\le\cdots\le w_k$. A minimizing set $T_i$ for $f_i=f_{e,i}$ consists of the $t_i$ lightest indices other than $i$, breaking ties by index. We induct on $k$, the pair case being immediate by AM--GM.

If $t_1<N$, set $B=\{1,\ldots,t_1+1\}$. For $i\in B$ and $r\ge t_1$ the sum of the $r$ lightest weights excluding $i$ is that excluding 1 minus $w_i-w_1$. After division by $C_r$ this favors $t_1$ over every larger size. Thus the minima on $B$ are unchanged on restricting to $B$. Induction there suffices since $D(k)$ is nonincreasing, as follows by comparing consecutive terms.

Suppose $t_1=N$. For each $i>1$ put $m_i=N-t_i$, $q_i=\sqrt{C_N/C_{t_i}}$, and draw arrows to $T_i-\{1\}$. Let $a_i$ count arrows from $i$ without reverse. Then $\sum a_i\le\sum m_i$ since each such arrow has a distinct missing reverse. Multiplying the desired sum by $C_N$, pair $w_i/w_1$ from the first term with the contributions of 1 and the $a_i$ unreciprocated arrows at $i$. They give at least $2q_i\sqrt{1+a_i}$ together. Each mutual pair contributes at least $2q_iq_j\ge2(q_i+q_j-1)$. Hence
\[
 \frac{C_N}2\sum_i f_i/w_i\ge
 \sum_{i>1}\left[q_i\sqrt{1+a_i}+(q_i-\tfrac12)(t_i-1-a_i)\right].
\]
The bracket is at least $(N+1+m_i-a_i)/2$, except possibly for $t_i=1$ and $N=2,3,4$. Indeed the difference is concave in $a_i$, and its endpoint tests are $t_iq_i\ge N$ and $q_i\sqrt{t_i}\ge m_i+1$. For $t=t_i\ge2$ use that $C_t/t^2$ increases from $t=2$ onwards (check $2,3$ and then use $(t+1)^2\le2t^2$). For the second test, $q_i^2\ge2^{m_i}$ and $2^{m+1}\ge(m+1)^2$ except at $m=2$, where $4t\ge9$ for $t\ge3$ and $tq_i^2=10$ for $t=2$. At $t=1$ both tests follow from $2^N-1\ge N^2$ for $N\ge5$. Summing gives the result outside the exceptions.

For an exception take $t_i=1$ and normalize $w_1=1$. Then $f_i=1$ and $w_j\ge2$ for $j\notin\{1,i\}$ by testing $\{1,j\}$. If $N=3,4$, each such $j$ has $f_j\ge(2N-2)/C_N$ since $r$ weights for $r\ge2$ total at least $2r-2$ and $(2r-2)/C_r$ decreases there. Pairing again with the first term gives
\[
 C_N\sum_j f_j/w_j\ge2\left(\sqrt{C_N}+(N-1)\sqrt{2N-2}\right)\ge N(N+1).
\]
For $N=2$ put $x=w_i$ and denote the other weight besides $w_1$ by $y\ge2$. If $x\ge2$ the two latter minima are one and the sum is at least $4/\sqrt3$. Otherwise the sum is
$(x+y)/3+1/x+(1+x)/(3y)\ge(3x+5)/6+1/x\ge5/6+\sqrt2>2$,
using monotonicity in $y\ge2$.
\end{proof}

\section{A shortest generator}

\begin{theorem}\label{short}
Suppose distinct generators meet in at most $h$ points, the minimum size is $k>h\ge1$, and the maximum point degree is at most $d\ge2$. Each shortest generator contains an abundant point if
\[
 k(d-1)(2^h-1)\left(1+\tfrac12(k-h)(d-1)\right)
           (1-2^{1-d})^{(k-h)/h}\le1.
\]
For linear systems this applies for every fixed $0<\delta<1$ and sufficiently large $k$ whenever $d\le(1-\delta)\log_2 k$.
\end{theorem}
\begin{proof}
Delete a shortest generator $e$ and call the remaining union family $\mathcal A$. Write $a=|\mathcal A|$, $b=|\{Y\setminus e:Y\in\mathcal A\}|$,
$c=|\{Y\in\mathcal A:e\subseteq Y\}|$ and $z_i=|\{Y\in\mathcal A:i\in Y\}|$ for $i\in e$. Restoring $e$ adds $b-c$ members, all containing $e$. If every $i\in e$ fails, $a-b>2z_i-c\ge z_i$ for each such $i$.

For each other generator $f$ meeting $e$, let $n_f$ count the members of $\mathcal A$ containing $f$, and let $\gamma_fn_f$ count those containing $f\setminus e$ but missing part of $f$. In each fiber of $Y\mapsto Y\setminus e$ the union is the unique largest member. Every other member misses some point present in that maximum. A generator covering this point in the maximum witnesses one of the $\gamma_f n_f$ events. Hence
$a-b\le\sum_f\gamma_f n_f$. Since $n_f\le z_i$ for $i\in e\cap f$, it suffices to show $\sum_f\gamma_f\le1$.

The projection $\mathcal P_f=\{Y\setminus f:Y\in\mathcal A\}$ has size $n_f$ by adjoining $f$. For each of at most $2^h-1$ possible proper traces on $e\cap f$, projection injects the counted members into $\mathcal P_f$. Each image $U$ has the following increasing property: for every $t\in f\setminus e$ there is a generator $g'\ne e,f$ containing $t$ with $g'\setminus f\subseteq U$. Indeed the original representation cannot use $f$.

The uniform member of $\mathcal P_f$ is stochastically dominated by the union of the projected generators other than $e,f$ chosen by independent fair bits. To see this, give indices positive costs with distinct subset sums and choose cheapest representations. These form a down-set, since replacing a sublist by a cheaper representation of the same union would lower total cost, even if indices coincide with the retained list. Under its uniform law each successive conditional bit probability is at most $1/2$ by deletion. Coupling to fair bits and taking unions proves the claim.

Test the property on $k-h$ chosen points of $f\setminus e$. Either each point has a selected generator through it, or some point has an unselected witness $g'$ whose entire projection is covered by selected generators. A collection of events depending on independent bits, each bit read by at most $h$ events, has joint probability at most the product of individual probabilities raised to $1/h$. This follows by integrating one bit at a time with H\"older exponents $h$, padding by constants. The successive partial $L^h$ norms combine into the full norms. For the first alternative every bit is read at most $h$ times by intersection with $f$, and each point has at most $d-1$ available generators. For the second, condition on the missing witness bit, of probability $1/2$, and test coverage on at least $k-h$ points of $g'\setminus f$. The same bounds hold by intersection with $g'$. There are at most $(k-h)(d-1)$ possible witnesses and at most $k(d-1)$ neighbors $f$. The union bound gives the displayed condition. For $h=1$ the final factor is at most $\exp(-(k-1)2^{1-d})$, proving the asymptotic assertion.
\end{proof}

\section{Expansion and Steiner designs}

Let $H(p)=-p\ln p-(1-p)\ln(1-p)$ with the endpoint convention $0\ln0=0$. Consider a $k$-uniform $d$-regular system with $n$ points, $g=nd/k$ generators and incidence matrix $B$ with points as rows. Set
\[
 \sigma^2=\max_{z\perp\mathbf1,\ z\ne0}
       \frac{\|B^{\mathsf T}z\|^2}{kd\|z\|^2}.
\]
\begin{theorem}\label{spec}
Fix $\eta>0$ and $0<\delta<1$. For sufficiently large $k$, the mean size in $\F$ is at least $n/2$ for a linear system as above if
\[
 \ln k\le d\le k^{1+\eta},\qquad d\sigma^2\le(1-\delta)\ln k .
\]
In particular the mean conclusion holds for every $2$-$(n,k,1)$ design with $n\le(1-\delta)k^2\ln k$ for sufficiently large $k$.
\end{theorem}
\begin{proof}
Select indices independently with probability $t$, and let $v_e$ be the probability that the resulting union contains $e$. Conditional on this containment, its selection bit has probability $t/v_e$ of being one. Subadditivity of conditional entropy, observing just containment for each bit, gives
\[
 \ln|\F|\ge \sum_e[H(t)-v_eH(t/v_e)] .
\]
If mean size is below $n/2$, more than a fraction $1-1/(2\alpha)$ of members have size at most $\alpha n$ for $1/2<\alpha<1$. If each such member contains at most $R$ generators then
\begin{equation}\label{upper}
 \ln|\F|<\ln\frac{2\alpha}{2\alpha-1}+\ln\sum_{j=0}^R\binom gj.
\end{equation}

For any $X$ of density $p\le\alpha$, the random fraction $|e\cap X|/k$ for a uniform generator has mean $p$ and variance at most $\sigma^2p(1-p)$ by testing $\one_X-p\mathbf1$. If its atom at one has mass $b$, between-group variance gives at least $b(1-p)^2/(1-b)$. Thus $b\le\sigma^2p/(1-p+\sigma^2p)$.

Choose $\alpha$ so close to $1/2$ that $(1-\delta)\alpha/(1-\alpha)<b_0=1-\delta/2$. Put $x=(\ln k)/d$, $B_0=b_0x/(1+b_0x)$, and choose $b_1\in(b_0,1)$ and $t=\min(1/2,1-\exp(-b_1x))$. We may take $R=\lfloor gB_0\rfloor$. The last logarithm in~\eqref{upper} is at most $gH(B_0)$ by weighting subsets with Bernoulli parameter $B_0$. Since $B_0<t$ for $0<x\le1$, we have $H(t)-H(B_0)\ge ax$ with $a>0$ independent of $k$: the ratio to $x$ is continuous and tends to infinity at zero.

Linearity makes the cover events of the $k$ points by generators other than $e$ independent. Thus
\[
 0\le v_e-t=(1-t)(1-(1-t)^{d-1})^k\le\exp(-k^{1-b_1}).
\]
Since $v_eH(t/v_e)\le H(v_e-t)$ by monotonicity of $uH(y/u)$ in $u\ge y$, this loss is uniformly $o(x)$ by the polynomial bound on $d$. The gap between the entropy bounds before the constant in~\eqref{upper} is at least $agx/2=an\ln k/(2k)\to\infty$.

For a Steiner design $d=(n-1)/(k-1)$ and $BB^{\mathsf T}=(d-1)\mathrm{Id}+\mathbf1\mathbf1^{\mathsf T}$, so $d\sigma^2=(d-1)/k$. If $n=k$ the claim is immediate. Otherwise full row rank implies $g\ge n$, hence $d\ge k$. Apply the first assertion with $\delta/2$ and $\eta=1$.
\end{proof}

\section{Random lists: counting and reconstruction}

We prove Theorem~\ref{random}. Write $d=gk/n$ for the expected point degree. If $k\ge n/2$, the empty set and support balance one another, and every other union covers at least half the support. A singleton generator also suffices by adjoining it. We may assume $2\le k<n/2$. Uniformity follows if every sequence of parameter choices with $n\to\infty$ admits a subsequence on which the failure probability tends to zero. Pass to subsequences as needed, taking bounded integer parameters constant.

Set $Q(m)=\binom mk/\binom nk$, and let $A_s$ count members of size at most $sn$. For $m\ge r=\lceil sn\rceil$,
\begin{equation}\label{small}
 \ln\E A_s\le\ln\binom nm-\ln\binom{n-r}{m-r}+gQ(m).
\end{equation}
Indeed each small union is in at least $\binom{n-r}{m-r}$ sets of size $m$. In one such set the number of possible unions is at most $2^M$ with $M$ the number of contained indices, binomial with parameters $g,Q(m)$. Its exponential moment is $(1+Q(m))^g$.

Independently choose a uniform $m'$-set $Y$, $m'\ge k$, and let $X$ be the union of the generators it contains. Write $a$ for the conditional expectation of $|Y\setminus X|/n$ given the list. Then
\begin{equation}\label{lower}
 \ln|\F|\ge\ln\binom n{m'}-nH(a),\qquad \E a\le\exp(-dQ(m')).
\end{equation}
For a fixed list, $X$ and the error vector recover $Y$, with error entropy at most $nH(a)$ by subadditivity and concavity. Given $Y$, a particular point of $Y$ is covered by one contained generator with probability $(k/m')Q(m')$ per trial. Finally, if no point is abundant, Markov's inequality for the uniform member gives
\begin{equation}\label{necessary}
 A_s/|\F|\ge (2s-1)/(2s)\qquad(s>1/2).
\end{equation}

We will use the following elementary bound. The probability that $t$ independent random generators cover a given set of $k$ points is at most $[1-(1-k/n)^t]^k$. Indeed conditioning on missing one point can only improve coverage of any set of other points: replace the forbidden point whenever selected by a uniform unselected point. By symmetry this produces the conditional law. Thus hitting that point and covering the other points have nonpositive covariance, and induction gives the bound.

\subsection{Bounded expected degree}

Suppose $d\le D$ and $k\to\infty$. A fixed index has no private point with probability at most $(1-e^{-2D})^k$, since $(1-k/n)^{g-1}\ge e^{-2D}$. With high probability at most a fraction $k^{-2}$ of indices lack private points. Hence $\ln|\F|\ge(1-k^{-2})g\ln2$ by taking sublists of the other indices.

An isolated generator gives abundance by doubling. Otherwise take a maximal matching of intersecting index pairs of size $r'$. Unmatched generators are disjoint and meet a matched endpoint, so $g\le(2k+2)r'$. Choose one deterministic representation for each uniform member. Under failure, on each matched pair the two selection bits are both zero with probability at least $1/2$ because the common point is absent with probability greater than $1/2$. The pair entropy is at most $\ln2+\tfrac12\ln3$, by first indicating the all-zero outcome. Thus
$\ln|\F|\le g\ln2-r'(\ln2-\tfrac12\ln3)$, contradicting the preceding bound for large $k$.

For fixed $k$, bounded $g$ gives disjointness with high probability. If $g\to\infty$, put $a_b=\binom{n-b}k/\binom nk$. One index is isolated with probability $a_k^{g-1}$, bounded below by a positive constant. Two specified indices are both isolated with probability $a_k a_{2k}^{g-2}=(1+o(1))a_k^{2g-2}$, since $\ln a_b=-kb/n+O_k(n^{-2})$ for $b=k,2k$, and $g=O(n)$. The variance of the count is therefore little-oh of its squared mean.

\subsection{Subexponential growth of the expected degree}

Let $L=\ln d\to\infty$, $s=3/5$, $\ell=\lceil2nL/k\rceil$ and $m=n-\ell$. The ratio of binomials in~\eqref{small} is at most $4^\ell$ for large $n$ by the product of $\ell$ factors, and $Q(m)\le(1-\ell/n)^k\le d^{-2}$. Consequently $\ln\E A_s=O(nL/k)$.

Choose a uniform sublist of exactly $t=\lfloor Bn/k\rfloor$ indices with $B=\min(\sqrt L,\tfrac18\ln(k/L))\to\infty$. Estimate its index set from its union by listing all contained generators. For each unselected index the probability of a false positive, averaged over lists, is at most
\[
 [1-(1-k/n)^t]^k\le\exp(-ke^{-2B})\le\exp(-k^{3/4}L^{1/4}).
\]
Since $k/L\to\infty$, with high probability over lists the conditional mean fraction of errors is at most $d^{-3}$ by Markov's inequality. Reconstruction as in~\eqref{lower} gives
\[
 \ln|\F|\ge\ln\binom gt-gH(d^{-3})
 \ge t\ln(g/t)-gH(d^{-3})=\omega(nL/k).
\]
Here $t\sim Bn/k$, $\ln(g/t)\sim L$ and $gH(d^{-3})=O(nL/(kd^2))$. Markov's inequality for $A_s$ now excludes~\eqref{necessary} with high probability.

\subsection{Exponential degree below a middle-layer cutoff}

Suppose $k\to\infty$, $\ln d\ge ck$ for a constant $c>0$, and $dQ(m_0)\le20$, where $m_0=\lceil n/2+\sqrt n/100\rceil$. Choose $m$ maximal with $dQ(m)\le20$. Then $m\ge m_0$, $dQ(m+1)>20$, and $m/n$ is bounded away from one, since $Q(m)\ge(1-(n-m)/(n-k+1))^k$.

If $v=m/n-1/2<1/k$, increase $m$ to $\lceil n/2+n/k\rceil$ and redefine $v$. This adjustment requires $k\le n/4$ eventually, since $v\ge1/(100\sqrt n)$ before adjustment. The successive ratios $Q(u+1)/Q(u)=(u+1)/(u+1-k)$ are at most $\exp(4k/n)$ in this range. Hence $dQ(m)=O(1)$ still, and $dQ(m+1)>20$. Set
$m'=m+\lceil4n\ln k/k\rceil+1<n$ for large $n$. The same ratios are at least $\exp(k/n)$, so $dQ(m')>20k^4$. By~\eqref{lower} and Markov's inequality, with high probability $a\le e^{-k}$ and
\begin{equation}\label{large}
 \ln|\F|\ge nH(m'/n)-O(\ln n)-nH(e^{-k}).
\end{equation}

Pass to a limit of $m/n$. If it is $q>1/2$, take $1/2<s<q$. The subtracted logarithm in~\eqref{small} is $\Omega(n)$ by Stirling's formula, $gQ(m)=O(n/k)$, and $H(m/n)-H(m'/n)=o(1)$. Thus~\eqref{large} and Markov's inequality exclude~\eqref{necessary} with high probability.

If $v\to0$, use $s=1/2+v/2$. Then $m-r\sim nv/2$ and $n-r\sim n/2$, so
$\ln\binom{n-r}{m-r}=\Omega(nv\ln(1/v))$ by the elementary binomial lower bound. Now $v\ge\max(1/k,1/(100\sqrt n))$, hence $\ln n+n/k=o(nv\ln(1/v))$. Also
\[
 \ln2-H(m'/n)=O(v^2+(\ln k)^2/k^2)=o(v\ln(1/v)).
\]
Equations~\eqref{small} and~\eqref{large} therefore give $A_s/|\F|\le\exp(-\Omega(nv\ln(1/v)))$ with high probability by Markov's inequality. This contradicts the order-$v$ lower bound in~\eqref{necessary}.

\subsection{Coverage at the cutoff}

It remains to consider fixed $k$ with $d\to\infty$, or growing $k$ with $dQ(m_0)>20$. If $n>2^{2k}$ take just the first $g_0=\lceil n2^k/(k(k-1))\rceil$ indices. These are available for large $n$: for growing $k$ use $Q(m_0)\le(m_0/n)^k\le(1+o(1))2^{-k}$. The expected number of pairs meeting in at least two points is $O(g_0^2k^4/n^2)=o(g_0)$ by summing over point pairs. Removing one index per offending pair leaves, with high probability, more than $g_0/2$ distinct linear members. They meet the hypothesis of Theorem~\ref{pack} with unit weights, since $g_0/2>n/D(k)$. This applies to the full union family.

For $n\le2^{2k}$ we necessarily have $k\to\infty$. Put
\[
 q=\binom{m_0-1}{k-1}\Big/\binom{n-1}{k-1}
   =(n/m_0)Q(m_0)\le e^{-\Omega(k)},\qquad \ell=\lfloor10/q\rfloor .
\]
For a fixed point $i$ the number of indices through it is binomial of mean $d>20/q$. The probability of fewer than $\ell$ is at most $e^{-\Omega(1/q)}$ by Chernoff's bound. Given which indices contain $i$, take the first $\ell$ of them if available and delete $i$ from each. The resulting independent uniform $(k-1)$-sets cover, by containment, an expected fraction $1-(1-q)^\ell\to1-e^{-10}$ of the $(m_0-1)$-sets outside $i$. Replacing a single remainder changes that fraction by at most $q$. The bounded differences inequality gives probability at most $\exp(-2(0.03)^2/(\ell q^2))$ of a fraction below $0.95$ for large $n$. Both errors sum to $o(1)$ over $i$ since $\ln n=O(k)$.

Covered fractions are nondecreasing on higher layers by taking prefixes of a random permutation. By the central limit theorem
$\PP(\mathrm{Bin}(n-1,1/2)\ge m_0-1)\to1-\Phi(0.02)>0.48$,
where $\Phi$ is the standard normal distribution function. Simultaneously for all $i$, with high probability a fair subset outside $i$ thus contains a generator minus $i$ from an incident generator with probability greater than $0.45$. In particular the support is full. For the intersection-closed family of complements, the probability of forcing $i$ by closure of a fair subset outside $i$ is then less than $0.55$. Indeed the complementary mask contains such a remainder only if the original mask lies below a closed set missing $i$. The activation theorem of~\cite[Section 5]{L} now gives mean size at least $n/2$ for $\F$. This exhausts the subsequences and proves Theorem~\ref{random}.\hfill$\square$
\paragraph{Acknowledgment and license.}
OpenAI Codex assisted with the mathematical arguments, checks and writing.
The text was generated primarily with AI. The author takes responsibility
for the paper. This work is distributed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}